\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Almost homogeneous left-invariant metrics on groups and lifts of isometries},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\hd}{\hat d}
\newcommand{\hl}{\hat\ell}
\newcommand{\one}{\mathbf 1}

\begin{document}
\title[Almost homogeneous left-invariant metrics]{Almost homogeneous left-invariant metrics on groups and lifts of isometries}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 30, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs, code and text under the contributor's supervision.
OpenAI Codex posed the question on the cost of lifts for a related class of metric spaces and proved in unpublished notes that the optimal constant for squares lies between $4/3$ and $3/2$.
Anthropic's Claude proved the sharp bounds, the case of general powers and the results on quasimorphisms, found the example in fixed dimension, and wrote the manuscript, the Lean file and the tests.
Both systems searched the literature.
OpenAI Codex also reviewed and revised the manuscript.
The paper has not been independently refereed.}

\begin{abstract}
    Let $d$ be a left-invariant pseudometric on a group and let $\hat d(x,y)=\sup_zd(xz,yz)$.
    We assume that $n\hat d(x,y)\le d(x^n,y^n)+\varepsilon$ for some $n\ge2$ and all $x,y$.
    Then $d$ is close to its homogenization $\rho(x,y)=\lim_Nd(x^N,y^N)/N$, and we find the optimal bounds
    $$
        -\frac{\varepsilon}{2n-1}\le d-\rho\le\frac{\varepsilon}{n-1}.
    $$
    The left bound is the main point.
    It follows from a recursion for products of conjugates of powers of one element.
    For $n=2$ we verified the finite estimate underlying the limit in Lean.
    We also show that $\rho(x,y)=\|F(x)-F(y)\|$ for a homogeneous quasimorphism $F$ with values in a Banach space and with defect at most $\varepsilon/(2n-2)$, which is again optimal.
    As an application we consider groups of isometries of a Banach space acting by permutations on a countable group with such a metric.
    The distances can be preserved up to $\varepsilon/(n-1)+\varepsilon/(2n-1)$ and an arbitrarily small error.
    For $n=2$ this is $4\varepsilon/3$.
    The constant is optimal already for a coordinate swap in dimension four.
\end{abstract}

\maketitle

\section{Introduction}

A norm on a vector space satisfies $\|nx-ny\|=n\|x-y\|$.
We study metrics on groups which have this property up to an additive error.
Let $G$ be a group with a left-invariant pseudometric $d$.
We put
$$
    \hd(x,y)=\sup_{z\in G}d(xz,yz)\in[0,\infty].
$$
This is the smallest bi-invariant function with $d\le\hd$, and $\hd=d$ if and only if $d$ is bi-invariant.
If $G$ acts by isometries on a metric space and $d(x,y)$ is the distance between $xo$ and $yo$ for a point $o$, then $\hd(x,y)$ is the supremum distance between the maps $x$ and $y$ on the orbit of $o$.
We fix an integer $n\ge2$ and $\varepsilon\ge0$ and assume that
\begin{equation}\label{eq:hom}
    n\,\hd(x,y)\le d(x^n,y^n)+\varepsilon\qquad(x,y\in G).
\end{equation}
In particular $\hd$ is finite.
The opposite inequality $\hd(x^n,y^n)\le n\,\hd(x,y)$ always holds, because $\hd$ is bi-invariant.

\begin{theorem}\label{thm:main}
    Let $d$ be a left-invariant pseudometric on a group $G$ which satisfies \eqref{eq:hom}.
    Then the limit $\rho(x,y)=\lim_{N\to\infty}d(x^N,y^N)/N$ exists and
    \begin{enumerate}
        \item[(a)] $\rho\le\hd\le\rho+\varepsilon/(n-1)$,
        \item[(b)] $d\le\hd\le d+\varepsilon/n$,
        \item[(c)] $\rho\le d+\varepsilon/(2n-1)$.
    \end{enumerate}
    For each $n$ none of the three constants $1/(n-1)$, $1/n$ and $1/(2n-1)$ can be replaced by a smaller one.
\end{theorem}

It follows that
\begin{equation}\label{eq:two}
    -\frac{\varepsilon}{2n-1}\le d(x,y)-\rho(x,y)\le\frac{\varepsilon}{n-1}\qquad(x,y\in G).
\end{equation}
Parts (a) and (b) are easy.
They give $\rho\le d+\varepsilon/n$, and the improvement in (c) is the main result.
For $n=2$ the constant changes from $1/2$ to $1/3$.
If $d$ is bi-invariant, then $\rho\le d$ and there is nothing to improve.
So (c) measures how much a metric which is only left-invariant can fall below its homogenization.
The proof considers products of conjugates of powers of one element $u$.
For $n=2$ the argument is short.
Three such factors reproduce themselves when we pass from $xy$ to $x^2y^2$, and this gives the bound $\varepsilon$ for the excess of any three factors over the length of $u$.

The next theorem describes the function $\rho$.
A map $F$ from $G$ to a real Banach space $B$ is a \emph{quasimorphism} if its \emph{defect}
$$
    D(F)=\sup_{x,y\in G}\|F(xy)-F(x)-F(y)\|
$$
is finite, and it is \emph{homogeneous} if $F(x^m)=mF(x)$ for $m\in\Z$.
Homogeneous quasimorphisms are constant on conjugacy classes.

\begin{theorem}\label{thm:quasi}
    \begin{enumerate}
        \item[(a)] Under the assumptions of Theorem \ref{thm:main} there are a real Banach space $B$ and a homogeneous quasimorphism $F:G\to B$ with
        $$
            \rho(x,y)=\|F(x)-F(y)\|\quad(x,y\in G),\qquad D(F)\le\frac{\varepsilon}{2(n-1)}.
        $$
        Any two such maps are related by a surjective linear isometry between the closed linear spans of their images.
        \item[(b)] Conversely, let $F:G\to B$ be a homogeneous quasimorphism.
        Then
        $$
            d_F(x,y)=\sup_{z\in G}\|F(zx)-F(zy)\|
        $$
        is a bi-invariant pseudometric with homogenization $\|F(x)-F(y)\|$.
        For every $n\ge2$ the smallest $\varepsilon$ for which $d_F$ satisfies \eqref{eq:hom} is $2(n-1)D(F)$.
    \end{enumerate}
\end{theorem}

Our motivation is the following question about isometries.
Let $G$ be countable and let $d$ satisfy \eqref{eq:hom}.
Take $B$ to be the closed linear span of $F(G)$ and assume that $B\ne\{0\}$ and that $F(G)$ is dense in $B$.
The first condition is equivalent to $\rho\not\equiv0$.
The density condition holds, for instance, if each element of $G$ is an $n$-th power, by Remark \ref{rem:dense}.
By \eqref{eq:two} the space $(G,d)$ is then a countable model of $B$ with a uniform error in the distances.
Let $\Gamma$ be a group of surjective linear isometries of $B$.
A \emph{lift} of $\Gamma$ is an action $\pi$ of $\Gamma$ on the set $G$ by permutations with
$$
    b(\pi)=\sup_{g\in\Gamma,\,x\in G}\|F(\pi(g)x)-gF(x)\|<\infty .
$$
Its cost is
$$
    a(\pi)=\sup_{g\in\Gamma,\,x,y\in G}\big|d(\pi(g)x,\pi(g)y)-d(x,y)\big|.
$$
By \cite[Theorem 1.1]{Bo2026Lift} a lift exists if and only if for every $v\in B$ and $\delta>0$ some subgroup of countable index in $\Gamma$ moves $v$ by at most $\delta$.
For example, this holds for countable $\Gamma$.
It is also proved there that $b(\pi)$ can then be made arbitrarily small.
We determine the cost.

\begin{theorem}\label{thm:lift}
    Let $C_n=\frac1{n-1}+\frac1{2n-1}$.
    \begin{enumerate}
        \item[(a)] In the above situation, if $\Gamma$ has a lift, then for every $\eta>0$ there is a lift with $b(\pi)\le\eta$ and $a(\pi)\le C_n\varepsilon+2\eta$.
        \item[(b)] Let $E$ be the Euclidean plane, $B=E\oplus_\infty E$ and $R(u,v)=(v,u)$.
        For every $n\ge2$ and $C<C_n$ there are a group $G=F_m\times\Z^8$, where $F_m$ is a free group of finite rank, and a left-invariant metric $d$ on $G$ satisfying \eqref{eq:hom} with some $\varepsilon>0$ and with $F(G)$ dense in $B$, such that
        $$
            \sup_{x,y\in G}\big|d(f(x),f(y))-d(x,y)\big|\ge C\varepsilon
        $$
        for every map $f:G\to G$ with $\sup_{x\in G}\|F(f(x))-RF(x)\|<\infty$.
    \end{enumerate}
\end{theorem}

In particular, for squares the optimal constant is $C_2=4/3$, and it is optimal already for the group $\Gamma=\{I,R\}$.
For a bi-invariant metric the proof of (a) gives the constant $1/(n-1)$, that is, $1$ for squares.
For an arbitrary countable metric space $X$ with a map $F:X\to B$ of dense image and $|d(x,y)-\|F(x)-F(y)\||\le\varepsilon$ the optimal constant is $2$ by \cite[Theorem 1.5]{Bo2026Lift}.
So the assumption \eqref{eq:hom} is useful here, but it does not reduce the problem to the abelian case.

In part (b) we have to exclude all maps $f$, and not only those which are natural for the group.
The idea is to consider a long path in $G$ whose image under $F$ is a polygon in $E$ with long edges and very small angles.
On each edge $d$ is smaller than $\rho$ by about $\varepsilon/(2n-1)$.
The image of the path under $f$ has to follow the same polygon in the second copy of $E$, where $d$ is larger than $\rho$ by about $\varepsilon/(n-1)$.
As the direction changes slowly, bounded errors of $f$ do not help to shorten the edges on average.

\subsection*{Related work}
Polymath \cite{Pol2018} studied functions $\ell$ on groups with $\ell(xy)\le\ell(x)+\ell(y)$ and $\ell(x^2)\ge2\ell(x)-c$.
For symmetric $\ell$ and $c=0$ they are given by homomorphisms to Banach spaces, and for $c>0$ there is a bound for $\ell([x,y])$ in terms of $c$.
Its optimal form and a description by quasimorphisms of defect at most $c$ are in \cite{Bo2026Comm}.
There the condition concerns single elements, and for the length of a bi-invariant metric it is the case $y=1$ of \eqref{eq:hom} with $n=2$.
In that setting the bound $c$ for the defect is sharp \cite[Corollary 1.3]{Bo2026Comm}.
Here we compare pairs of elements, which gives $\varepsilon/2$ for $n=2$, and the metric is not assumed to be bi-invariant.
The space $B$ in Theorem \ref{thm:quasi} is constructed from an asymptotic cone.
Asymptotic cones of groups with bi-invariant metrics were used in a similar way by Calegari and Zhuang \cite{CaZh2011} and K\k{e}dra \cite{Ked2023}.
For quasimorphisms and commutators we refer to Bavard \cite{Ba1991} and Calegari \cite{Cal2009}.

We checked literature databases and preprint servers in December 2026 and did not find Theorems \ref{thm:main}--\ref{thm:lift}, but we cannot exclude earlier versions in another language.

\section{Products of conjugates}\label{sec:main}

In this section we prove the inequalities in Theorem \ref{thm:main}.
Let $\ell(g)=d(1,g)$ and $\hl(g)=\hd(1,g)=\sup_{z\in G}\ell(z^{-1}gz)$.
Then $d(x,y)=\ell(x^{-1}y)$ and $\hd(x,y)=\hl(x^{-1}y)$.
Both functions are subadditive and symmetric, and $\hl$ is constant on conjugacy classes.
Putting $x=p^{-1}$ and $y=q$ we write \eqref{eq:hom} as
\begin{equation}\label{eq:pq}
    n\,\hl(pq)\le\ell(p^nq^n)+\varepsilon\qquad(p,q\in G).
\end{equation}
We shall often use the identity
\begin{equation}\label{eq:power}
    (xu)^N=x^N\,u_{N-1}u_{N-2}\cdots u_0,\qquad u_i=x^{-i}ux^i .
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:main}(a) and (b)]
    Since $\hd$ is bi-invariant, we have
    $$
        \hd(x^{N+M},y^{N+M})\le\hd(x^N,y^N)+\hd(x^M,y^M).
    $$
    So $\hd(x^N,y^N)/N$ converges to its infimum $\rho(x,y)$, and $\rho\le\hd$.
    By \eqref{eq:hom} we have $n\hd(x,y)\le\hd(x^n,y^n)+\varepsilon$.
    Iterating this gives
    \begin{equation}\label{eq:iter}
        \hd(x,y)\le n^{-k}\hd(x^{n^k},y^{n^k})+\varepsilon\sum_{i=1}^kn^{-i},
    \end{equation}
    and (a) follows as $k\to\infty$.
    For (b) we take $p=1$ in \eqref{eq:pq} and get $n\hl(q)\le\ell(q^n)+\varepsilon\le n\ell(q)+\varepsilon$.
    By (b) we can use $d$ in place of $\hd$ in the definition of $\rho$.
\end{proof}

For (c) we fix $u\in G$.
A \emph{block} is an expression $g^{-1}u^mg$ with $g\in G$ and integer weight $m\ge1$.
We keep the chosen weight even when the same element admits several such expressions.
For $k\ge1$ let
$$
    A_k=\sup\big(\hl(v_1v_2\cdots v_k)-(m_1+\dots+m_k)\,\ell(u)\big),
$$
where the supremum is over all blocks $v_1,\dots,v_k$, and $m_i$ is the weight of $v_i$.

\begin{lemma}\label{lem:blocks}
    We have
    \begin{enumerate}
        \item[(a)] $-k\ell(u)\le A_k\le k\varepsilon/n$ and $A_{k+l}\le A_k+A_l$ for $k,l\ge1$,
        \item[(b)] $nA_k\le\varepsilon+A_{n(k-2)+1}$ for $k\ge2$.
    \end{enumerate}
\end{lemma}

\begin{proof}
    The lower bound in (a) follows from $\hl\ge0$ with all weights equal to one, and the second inequality from the subadditivity of $\hl$.
    So the upper bound needs a proof only for $k=1$, and there \eqref{eq:pq} gives $n\hl(u^m)\le\ell(u^{nm})+\varepsilon\le nm\ell(u)+\varepsilon$.

    For (b) let $v_1,\dots,v_k$ be blocks with weights $m_i$.
    Conjugating all of them by the same element we may assume that $v_1=u^{m_1}$.
    We put $p=v_1$ and $q=v_2v_3\cdots v_k$.
    Then
    $$
        n\,\hl(pq)\le\ell(p^nq^n)+\varepsilon\le nm_1\ell(u)+\hl(q^n)+\varepsilon .
    $$
    If $k=2$, then $q^n$ is a block of weight $nm_2$.
    Otherwise let $q'=v_3\cdots v_k$.
    By \eqref{eq:power} the element $q^n=(v_2q')^n$ is the product of the block $v_2^n$ and of $n$ conjugates of $q'$, each of which is a product of $k-2$ blocks.
    So in both cases $q^n$ is a product of $1+n(k-2)$ blocks with total weight $n(m_2+\dots+m_k)$, and
    $$
        n\,\hl(v_1\cdots v_k)\le n(m_1+\dots+m_k)\ell(u)+A_{n(k-2)+1}+\varepsilon .
    $$
    It remains to take the supremum.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}(c)]
    By Lemma \ref{lem:blocks}(a) the limit $r=\lim_kA_k/k=\inf_kA_k/k$ exists and is finite.
    We claim that
    \begin{equation}\label{eq:r}
        r\le\frac{\varepsilon}{2n-1}.
    \end{equation}
    For $n=2$ and $k=3$ Lemma \ref{lem:blocks}(b) says that $2A_3\le\varepsilon+A_3$.
    So $A_3\le\varepsilon$ and $r\le\varepsilon/3$.

    Let $n\ge3$ and $c_k=A_k-rk\ge0$.
    With $k'=n(k-2)+1$ Lemma \ref{lem:blocks}(b) gives
    $$
        nc_k\le\varepsilon-(2n-1)r+c_{k'} .
    $$
    Suppose that $\gamma=(2n-1)r-\varepsilon>0$.
    Let $k_0=3$ and $k_{j+1}=n(k_j-2)+1$.
    This sequence is strictly increasing and $k_j\le3n^j$.
    From $c_{k_{j+1}}\ge nc_{k_j}+\gamma$ we get $c_{k_j}\ge\gamma(n^j-1)/(n-1)$, so $c_{k_j}/k_j$ does not tend to zero.
    This contradicts $A_k/k\to r$ and proves \eqref{eq:r}.

    Now let $x\in G$.
    By \eqref{eq:power} the element $x^{-N}(xu)^N$ is a product of $N$ blocks of weight one.
    Therefore
    $$
        \hd(x^N,(xu)^N)\le N\ell(u)+A_N .
    $$
    Dividing by $N$ we obtain $\rho(x,xu)\le\ell(u)+r\le d(x,xu)+\varepsilon/(2n-1)$.
\end{proof}

\begin{remark}\label{rem:rate}
    For $n=2$ the proof gives the explicit estimate
    $$
        d(x^{3N}z,(xu)^{3N}z)\le N(3d(x,xu)+\varepsilon)\qquad(x,u,z\in G,\ N\ge1).
    $$
    The accompanying Lean file contains a proof of this statement from the axioms of a left-invariant pseudometric and \eqref{eq:hom}.
    The identity behind it is $(vw)^2=v\cdot w^2\cdot w^{-1}vw$.
    If $v$ and $w$ are blocks, then the right-hand side has only three blocks.
\end{remark}

\section{Quasimorphisms}\label{sec:quasi}

We write $[a,b]=a^{-1}b^{-1}ab$.
For $N=n^k$ we apply \eqref{eq:iter} to $t$ and $w^{-1}tw$.
Since
$$
    \hd(t^N,w^{-1}t^Nw)=\hl(t^{-N}w^{-1}t^Nw)\le2\hl(w),
$$
we obtain in the limit
\begin{equation}\label{eq:comm}
    \hl([t,w])=\hd(t,w^{-1}tw)\le\frac{\varepsilon}{n-1}\qquad(t,w\in G).
\end{equation}

\begin{proof}[Proof of Theorem \ref{thm:quasi}(a)]
    Let $\mathcal C$ be the group of all sequences $a=(a_k)_{k\ge0}$ in $G$ with $\sup_kn^{-k}\hl(a_k)<\infty$, with termwise multiplication, and let
    $$
        p(a)=\limsup_{k\to\infty}n^{-k}\hl(a_k).
    $$
    The function $p$ is symmetric, subadditive and conjugation-invariant, so $\mathcal N=\{p=0\}$ is a normal subgroup.
    By \eqref{eq:comm} it contains all commutators.
    Hence $A=\mathcal C/\mathcal N$ is abelian, and $p$ is well defined on $A$ and vanishes only at zero.
    We write $A$ additively.
    From $n\hl(g)-\varepsilon\le\hl(g^n)\le n\hl(g)$ we get $p(na)=np(a)$.
    If $0\le m\le n^k$, then
    $$
        n^kp(a)\le p(ma)+p((n^k-m)a)\le mp(a)+(n^k-m)p(a),
    $$
    and so $p(ma)=mp(a)$.
    It follows that $A$ is torsion-free and that $p$ extends to a norm on the rational vector space $A\otimes\Q$.
    Its completion is a real Banach space.

    Let $F(x)$ be the class of the sequence $(x^{n^k})_k$.
    Then
    $$
        \|F(x)-F(y)\|=\limsup_{k\to\infty}n^{-k}\hd(x^{n^k},y^{n^k})=\rho(x,y),
    $$
    and $F(x^m)=mF(x)$ for all $m\in\Z$.

    We show that $D(F)<\infty$.
    Let $h_k=\hd\big((xy)^{n^k},x^{n^k}y^{n^k}\big)$, $X=x^{n^k}$ and $Y=y^{n^k}$.
    We can pass from $(XY)^n$ to $X^nY^n$ by $n(n-1)/2$ exchanges of neighbours $YX$ into $XY$.
    By \eqref{eq:comm} each of them costs at most $\varepsilon/(n-1)$ in $\hd$.
    Therefore
    $$
        h_{k+1}\le\hd\big((xy)^{n^{k+1}},(XY)^n\big)+\hd\big((XY)^n,X^nY^n\big)\le nh_k+\frac{n\varepsilon}2 .
    $$
    As $h_0=0$, the numbers $n^{-k}h_k$ are bounded by a constant independent of $x$ and $y$.
    Their upper limit is $\|F(xy)-F(x)-F(y)\|$.

    For the optimal bound we use that $[a,b]^{2j}$ is a product of $j+1$ commutators \cite[Example 2.6]{Cu1981}.
    Since $\|F(g)\|=\rho(1,g)\le\hl(g)$, by \eqref{eq:comm} we get
    $$
        \|F([a,b])\|=\frac{\|F([a,b]^{2j})\|}{2j}\le\frac{j+1}{2j}\cdot\frac{\varepsilon}{n-1}\longrightarrow\frac{\varepsilon}{2(n-1)}\qquad(j\to\infty).
    $$
    Let $\varphi$ be a functional of norm at most one.
    Then $\varphi\circ F$ is a real homogeneous quasimorphism.
    By Bavard's defect formula \cite{Ba1991}, in the form of \cite[Lemma 2.24]{Cal2009}, its defect is $\sup_{a,b}|\varphi(F([a,b]))|\le\varepsilon/(2n-2)$.
    Taking the supremum over $\varphi$ we get the bound for $D(F)$.

    Finally we show uniqueness.
    For $x_1,\dots,x_s\in G$, $m_i\in\Z$ and any homogeneous quasimorphism $F$ with $\|F(x)-F(y)\|=\rho(x,y)$ the difference between $F(x_1^{Nm_1}\cdots x_s^{Nm_s})$ and $N\sum_im_iF(x_i)$ is bounded in $N$.
    Hence
    $$
        \Big\|\sum_{i=1}^sm_iF(x_i)\Big\|=\lim_{N\to\infty}\frac1N\,\rho\big(1,x_1^{Nm_1}\cdots x_s^{Nm_s}\big)
    $$
    is determined by $\rho$.
    So two such maps differ by a linear isometry between the closed linear spans of their images.
\end{proof}

\begin{remark}\label{rem:dense}
    If each element of $G$ is an $n$-th power and $B$ is the closed linear span of $F(G)$, then $F(G)$ is dense in $B$.
    Indeed, let $v=\sum_ic_iF(x_i)$, let $m_i$ be the integer part of $n^kc_i$ and choose $y\in G$ with $y^{n^k}=x_1^{m_1}\cdots x_s^{m_s}$.
    Then $\|F(y)-v\|=O(n^{-k})$.
\end{remark}

\begin{proof}[Proof of Theorem \ref{thm:quasi}(b)]
    Let $\Delta=D(F)$ and
    \begin{equation}\label{eq:S}
        S(g)=\sup_{t\in G}\|F(tg)-F(t)\| .
    \end{equation}
    The definition of the defect gives
    \begin{equation}\label{eq:SF}
        \|F(g)\|\le S(g)\le\|F(g)\|+\Delta .
    \end{equation}
    Substituting $t=zx$ we see that $d_F(x,y)=S(x^{-1}y)$.
    Since $F$ is constant on conjugacy classes, $S(h^{-1}gh)=S(g)$.
    So $d_F$ is a bi-invariant pseudometric.
    The norm of $F(x^{-N}y^N)-N(F(y)-F(x))$ is at most $\Delta$.
    Together with \eqref{eq:SF} this gives the homogenization $\|F(x)-F(y)\|$.

    Let $y=xg$ and $g_i=x^{-i}gx^i$.
    By \eqref{eq:power} we have $x^{-n}y^n=g_{n-1}\cdots g_1g_0$.
    For $z\in G$ we write
    $$
        F(zx^{-n}y^n)-F(z)=\sum_{i=0}^{n-1}\big(F(y_ig_i)-F(y_i)\big),\qquad y_i=zg_{n-1}g_{n-2}\cdots g_{i+1}.
    $$
    Conjugation by $x^i$ shows that the $i$-th summand is $F(t_ig)-F(t_i)$ with $t_i=x^iy_ix^{-i}$.
    Any two summands differ by at most $2\Delta$, as each of them differs from $F(g)$ by at most $\Delta$.
    The element $t_{n-1}=x^{n-1}zx^{1-n}$ can be prescribed by the choice of $z$.
    Given $\eta>0$ we choose it so that $\|F(t_{n-1}g)-F(t_{n-1})\|\ge S(g)-\eta$.
    Then
    $$
        S(x^{-n}y^n)\ge n(S(g)-\eta)-2(n-1)\Delta .
    $$
    This is \eqref{eq:hom} with $\varepsilon=2(n-1)\Delta$.

    Conversely, if $d_F$ satisfies \eqref{eq:hom} with some $\varepsilon$, then part (a) and its uniqueness statement give $\Delta\le\varepsilon/(2n-2)$.
\end{proof}

For the examples we need quasimorphisms on free groups with prescribed values.
Let $F_m$ be the free group with basis $s_1,\dots,s_m$.

\begin{lemma}\label{lem:q}
    There is a homogeneous quasimorphism $q:F_m\to\R$ with $D(q)\le1$, $q(s_i)=0$ for all $i$ and
    $$
        q(s_1s_2\cdots s_j)=j-1\qquad(1\le j\le m).
    $$
\end{lemma}

\begin{proof}
    We order the letters by $s_1<s_1^{-1}<s_2<s_2^{-1}<\dots<s_m<s_m^{-1}$ and put $\sigma(a,b)=1$ if $a<b$, $\sigma(a,b)=-1$ if $a>b$.
    Let $\eta(s_i^{\pm1})=\pm1$.
    For a reduced word we define
    $$
        W(a_1\cdots a_l)=\frac12\sum_{i=1}^l\eta(a_i)+\frac12\sum_{i=1}^{l-1}\sigma(a_i^{-1},a_{i+1}).
    $$
    Then $W(g^{-1})=-W(g)$.
    Let $g=ac$ and $h=c^{-1}b$ be reduced products such that $ab$ is reduced, and assume first that $a,b,c$ are nonempty.
    Let $\alpha$ be the inverse of the last letter of $a$, $\beta$ the first letter of $b$ and $\gamma$ the first letter of $c$.
    These three letters are distinct, and
    $$
        2\big(W(gh)-W(g)-W(h)\big)=\sigma(\alpha,\beta)-\sigma(\alpha,\gamma)-\sigma(\gamma,\beta)\in\{-1,1\},
    $$
    because the other terms cancel, and $\sigma(\alpha,\beta)$ equals $\sigma(\alpha,\gamma)$ or $\sigma(\gamma,\beta)$.
    If one of the words $a,b,c$ is empty, at most one of these three signs remains.
    So $D(W)\le1/2$, and the homogenization $q(g)=\lim_NW(g^N)/N$ has defect at most $1$ \cite[Lemma 2.21 and Corollary 2.59]{Cal2009}.

    We have $q(1)=0$.
    For a nonempty cyclically reduced word $q$ is given by the formula for $W$ with the additional term $\frac12\sigma(a_l^{-1},a_1)$.
    We have $\sigma(s_i^{-1},s_i)=-1$, hence $q(s_i)=0$.
    In $s_1\cdots s_j$ with $j\ge2$ there are $j-1$ transitions with sign $1$ and one with sign $-1$.
    So $q(s_1\cdots s_j)=\frac12(j+(j-1)-1)=j-1$.
\end{proof}

\begin{proof}[Proof of the optimality in Theorem \ref{thm:main}]
    For (a) let $d(x,y)=1$ for $x\ne y$ in $G=\Z$.
    Then \eqref{eq:hom} holds with $\varepsilon=n-1$, while $\rho=0$ and $\hd=1=\varepsilon/(n-1)$ for distinct points.

    For (b) let $H$ be a subgroup of $G$ which is not normal, and let $d(x,y)=0$ if $x^{-1}y\in H$ and $d(x,y)=1$ otherwise.
    Then $\hd\le1$, so \eqref{eq:hom} holds with $\varepsilon=n$.
    If $u\in H$ and some conjugate of $u$ is not in $H$, then $\hd(1,u)=1=d(1,u)+\varepsilon/n$.

    For (c) let $q$ be the quasimorphism from Lemma \ref{lem:q} on $F_2$, $t=s_2$ and $S$ as in \eqref{eq:S} with $F=q$.
    We put
    $$
        \ell(g)=\inf_{i\in\Z}S(t^{-i}g),\qquad d(x,y)=\ell(x^{-1}y).
    $$
    Symmetry and conjugation invariance of $S$ give $S(t^{-i}g^{-1})=S(t^ig)$.
    Also $S(t^{-i-j}gh)\le S(t^{-i}g)+S(t^{-j}h)$, since $t^{-i-j}gh$ is the product of $t^{-j}(t^{-i}g)t^j$ and $t^{-j}h$.
    Thus $\ell$ is symmetric and subadditive, so $d$ is a left-invariant pseudometric.
    Taking $t^i$ as the base point in \eqref{eq:S} gives $S(t^{-i}g)\ge|q(g)-q(t^i)|=|q(g)|$.
    Consequently
    $$
        |q(g)|\le\ell(g)\le\hl(g)\le S(g)\le|q(g)|+1 .
    $$
    For $y=xg$ the element $x^{-n}y^n$ is a product of $n$ conjugates of $g$, hence $|q(x^{-n}y^n)|\ge n|q(g)|-(n-1)$.
    Therefore
    $$
        n\hl(g)-\ell(x^{-n}y^n)\le n|q(g)|+n-n|q(g)|+n-1=2n-1 ,
    $$
    and \eqref{eq:hom} holds with $\varepsilon=2n-1$.
    As in the previous proof, $\rho(x,y)=|q(x)-q(y)|$.
    Finally $d(s_1,s_1t)=\ell(t)=0$ and $\rho(s_1,s_1t)=q(s_1s_2)-q(s_1)=1=\varepsilon/(2n-1)$.
\end{proof}

In (b) and (c) we have used pseudometrics.
If the $n$-th roots in $G$ are unique, then $d(x,y)+\tau\one_{x\ne y}$ is a metric which satisfies \eqref{eq:hom} with $\varepsilon+(n-1)\tau$ in place of $\varepsilon$, and we can take $\tau$ arbitrarily small.
So metrics on free groups show that the constants are optimal.

\section{The upper bound for lifts}

\begin{proof}[Proof of Theorem \ref{thm:lift}(a)]
    By \cite[Theorem 1.1]{Bo2026Lift} there is a lift $\pi$ with $b(\pi)\le\eta$.
    For countable $\Gamma$ this can be seen directly.
    We choose a countable dense set $Y\subset B$ with $\Gamma Y=Y$ and let $\Gamma$ act on $Y\times\N$ by $g(y,i)=(gy,i)$.
    Every nonempty open subset of $B$ contains $F(x)$ for infinitely many $x\in G$ and $y$ for infinitely many $(y,i)\in Y\times\N$.
    So by the back-and-forth argument there is a bijection $\theta:G\to Y\times\N$ such that $F(x)$ and the first coordinate of $\theta(x)$ differ by at most $\eta/2$ for each $x$.
    We put $\pi(g)=\theta^{-1}g\theta$.

    Let $e(x,y)=d(x,y)-\|F(x)-F(y)\|$.
    By \eqref{eq:two} any two values of $e$ differ by at most $C_n\varepsilon$.
    For $x'=\pi(g)x$ and $y'=\pi(g)y$ we have
    $$
        |d(x',y')-d(x,y)|\le|e(x',y')-e(x,y)|+\big|\|F(x')-F(y')\|-\|gF(x)-gF(y)\|\big|,
    $$
    and the last term is at most $2b(\pi)$.
    Hence $a(\pi)\le C_n\varepsilon+2\eta$.
\end{proof}

For special isometries the cost can be smaller.
For example, $x\mapsto x^{-1}$ is a lift of $-I$ without any error in $F$.
Since $\hd(x^{-1},y^{-1})=\hd(x,y)$, its cost is at most $\varepsilon/n$ by Theorem \ref{thm:main}(b).

\section{The swap of two planes}

In this section we prove Theorem \ref{thm:lift}(b).
Let $E$ be the Euclidean plane with inner product $\langle\cdot,\cdot\rangle$.
We fix $n\ge2$, $0<\alpha\le1$, $0<\tau\le1$ and an integer $m\ge3$, and put
$$
    \Delta=1+\alpha,\qquad\delta=\frac\alpha m,\qquad e_j=(\cos j\delta,\sin j\delta)\quad(1\le j\le m).
$$
Let $p_j=s_1s_2\cdots s_j\in F_m$.

\begin{lemma}\label{lem:Q}
    There is a homogeneous quasimorphism $Q:F_m\to E$ with $D(Q)\le\Delta$, $Q(s_j)=0$ for all $j$ and $Q(p_j)-Q(p_{j-1})=e_j$ for $2\le j\le m$.
\end{lemma}

\begin{proof}
    Let $q$ be as in Lemma \ref{lem:q} and let $q_i$ be the composition of $q$ with the endomorphism of $F_m$ which fixes $s_1,\dots,s_i$ and sends the other generators to $1$.
    Then $q_i$ is a homogeneous quasimorphism with $D(q_i)\le1$, $q_i(s_j)=0$ and $q_i(p_j)=\min(i,j)-1$.
    Moreover $q_1=0$.
    We put
    $$
        Q=\sum_{i=2}^me_i(q_i-q_{i-1})=\sum_{i=2}^{m-1}(e_i-e_{i+1})q_i+e_mq_m .
    $$
    The second expression gives $D(Q)\le1+m\delta=\Delta$, and the first one gives $Q(p_j)=e_2+\dots+e_j$.
\end{proof}

Let $h:F_m\to E$ be the homomorphism with $h(s_j)=e_j$.
We choose $\lambda\ge20$ with
\begin{equation}\label{eq:lambda}
    \lambda\sin^2(\delta/2)\ge\Delta .
\end{equation}

\begin{lemma}\label{lem:words}
    If $w\in F_m$ is represented by a word of length $l$ in the letters $s_j^{\pm1}$, then
    $$
        \|\lambda h(w)+Q(w)\|\le\lambda l .
    $$
\end{lemma}

\begin{proof}
    For the empty word both sides are zero, so assume $l\ge1$.
    Let $k$ be the largest number of letters of the word with the same index, and let $i$ be such an index.
    We move all letters $s_i^{\pm1}$ to the front and replace the other letters by conjugates.
    So $w=s_i^{r}g_1\cdots g_{l-k}$, where $r\in\Z$ and every $g_j$ is a conjugate of a letter.
    Since $Q$ vanishes on $s_i^r$ and on all $g_j$, we get $\|Q(w)\|\le(l-k)\Delta$.

    The vector $v=h(w)$ is a sum of unit vectors $f_1,\dots,f_l$ of the form $\pm e_j$, and
    $$
        l^2-\|v\|^2=\frac12\sum_{a,b=1}^l\|f_a-f_b\|^2 .
    $$
    If $f_a$ and $f_b$ come from letters with different indices, then $\|f_a-f_b\|\ge2\sin(\delta/2)$, because the angle between the lines spanned by them is between $\delta$ and $\alpha\le1$.
    For each $a$ there are at least $l-k$ such $b$.
    Hence $l^2-\|v\|^2\ge2l(l-k)\sin^2(\delta/2)$ and
    $$
        \|v\|\le l-\frac{l^2-\|v\|^2}{2l}\le l-(l-k)\sin^2(\delta/2).
    $$
    Together with \eqref{eq:lambda} this gives the lemma.
\end{proof}

\subsection*{The metric}
Let $A=(\Z+\sqrt2\,\Z)^2$.
This is a dense subgroup of $E$ isomorphic to $\Z^4$.
On $P=F_m\times A$ we consider the homogeneous quasimorphism
$$
    H(w,v)=\lambda h(w)+Q(w)+v .
$$
Its defect is at most $\Delta$ and its image is dense, since it contains $A$.
Let $S$ be defined by \eqref{eq:S} for $H$ in place of $F$.
We regard the letters $s_j^{\pm1}$ and the elements $p_j$ as elements of $P$.
In a factorization of $k\in P$ we may use a letter at price $\lambda$ or any element $g\in P$ at price $S(g)$.
We record which price we use for each factor, even if both choices are available.
Let $L(k)$ be the infimum of the total prices of all such products equal to $k$.

\begin{lemma}\label{lem:L}
    The function $L$ is symmetric and subadditive, $\|H(k)\|\le L(k)\le S(k)$ for $k\in P$, and $L(s_j)=\lambda$.
\end{lemma}

\begin{proof}
    Only the lower bound for $L$ requires a proof, because then $L(s_j)\ge\|H(s_j)\|=\lambda$.
    In a given product we move the letters charged at $\lambda$ to the front.
    Their number $l$ and the prices of the other factors do not change, since $S$ is constant on conjugacy classes.
    So $k=wg_1\cdots g_r$, where $w$ is a word of length $l$.
    By Lemma \ref{lem:words} we have $\|H(w)\|\le\lambda l$, and multiplication by $g_i$ on the right changes $H$ by a vector of norm at most $S(g_i)$.
\end{proof}

Now let $G=P\times A\cong F_m\times\Z^8$.
We put
$$
    \kappa=\frac{2n-1}{n-1}\,\Delta,\qquad J(v)=\|v\|+\kappa\one_{v\ne0}\quad(v\in A),
$$
$$
    \ell(k,v)=\max\{L(k),J(v)\}+\tau\one_{(k,v)\ne1},\qquad d(x,y)=\ell(x^{-1}y).
$$
The function $J$ is symmetric and subadditive, so $d$ is a left-invariant metric on $G$.

\begin{lemma}\label{lem:metric}
    The metric $d$ satisfies \eqref{eq:hom} with $\varepsilon=(2n-1)\Delta+(n-1)\tau$.
    The map $F(k,v)=(H(k),v)$ is the homogeneous quasimorphism from Theorem \ref{thm:quasi}(a) for $d$, and it has dense image in $B=E\oplus_\infty E$.
\end{lemma}

\begin{proof}
    Since $L\le S$ and $S$ is constant on conjugacy classes, we have
    $$
        \hl(k,v)\le\max\{S(k),J(v)\}+\tau .
    $$
    Let $x\ne y$ and $x^{-1}y=(k,v)$.
    Then $x^{-n}y^n=(k',nv)$, where $k'$ is a product of $n$ conjugates of $k$.
    This element is not trivial, because $n$-th roots in $F_m\times\Z^8$ are unique.
    By Lemma \ref{lem:L} and \eqref{eq:SF} we have
    $$
        L(k')\ge\|H(k')\|\ge n\|H(k)\|-(n-1)\Delta\ge nS(k)-(2n-1)\Delta .
    $$
    Moreover $J(nv)\ge nJ(v)-(n-1)\kappa=nJ(v)-(2n-1)\Delta$.
    Hence
    $$
        \begin{aligned}
            \ell(k',nv)&\ge n\max\{S(k),J(v)\}-(2n-1)\Delta+\tau\\
            &\ge n\hl(k,v)-(2n-1)\Delta-(n-1)\tau .
        \end{aligned}
    $$

    Clearly $F$ is a homogeneous quasimorphism with dense image.
    For $x=(g,v)$ and $y=(g',v')$ the distance $d(x^N,y^N)$ differs from the maximum of $\|H(g^{-N}g'^N)\|$ and $N\|v-v'\|$ by a bounded amount, and $H(g^{-N}g'^N)$ differs from $N(H(g')-H(g))$ by at most $\Delta$ in norm.
    So $\rho(x,y)=\|F(x)-F(y)\|$, and the uniqueness in Theorem \ref{thm:quasi}(a) applies.
\end{proof}

\subsection*{The lower bound}

\begin{proposition}\label{prop:lower}
    Let $f:G\to G$ be a map with
    $$
        b=\sup_{x\in G}\|F(f(x))-RF(x)\|<\infty,\qquad a=\sup_{x,y\in G}|d(f(x),f(y))-d(x,y)| .
    $$
    Then
    $$
        a\ge1+\kappa-\frac{40}{m-1}.
    $$
\end{proposition}

\begin{proof}
    We may assume that $a<1+\kappa$.
    As $\kappa\le3\Delta$ and $\Delta\le2$, we have
    \begin{equation}\label{eq:twenty}
        2a+3\Delta\le2+9\Delta\le20 .
    \end{equation}
    For $1\le j\le m$ let $x_j=(p_j,0)$, $f(x_j)=(k_j,z_j)$ and $w_j=z_j-H(p_j)$.
    We first show that
    \begin{equation}\label{eq:w}
        \|w_i-w_j\|\le2a+3\Delta\qquad(1\le i,j\le m).
    \end{equation}

    Let $c\in E$ be a unit vector.
    For $N\ge1$ choose $g_N\in P$ with $\|H(g_N)-Nc\|\le1$ and put $y_N=(g_N,0)$ and $f(y_N)=(g_N',z_N')$.
    By the definition of $b$ the elements $H(g_N')$ are bounded in $N$ and $\|z_N'-Nc\|\le b+1$.
    For $g,k\in P$ we have
    $$
        \|H(g)-H(k)\|-\Delta\le L(g^{-1}k)\le\|H(g)-H(k)\|+2\Delta
    $$
    by Lemma \ref{lem:L} and \eqref{eq:SF}.
    So for large $N$ the numbers
    $$
        d(y_N,x_j)-\|H(g_N)-H(p_j)\|-\tau
    $$
    are between $-\Delta$ and $2\Delta$.
    On the other side $L(g_N'^{-1}k_j)$ is bounded in $N$, while $\|z_N'-z_j\|\to\infty$.
    Hence for large $N$
    $$
        d(f(y_N),f(x_j))=\|z_N'-z_j\|+\kappa+\tau .
    $$
    The difference $d(y_N,x_i)-d(y_N,x_j)$ changes by at most $2a$ when we apply $f$.
    Therefore the numbers
    $$
        \|z_N'-z_i\|-\|z_N'-z_j\|\quad\text{and}\quad\|H(g_N)-H(p_i)\|-\|H(g_N)-H(p_j)\|
    $$
    differ by at most $2a+3\Delta$.
    For any $v_N=Nc+O(1)$ and fixed $u,v\in E$, rationalizing the difference gives
    $$
        \|v_N-u\|-\|v_N-v\|
        =\frac{2\langle v_N,v-u\rangle+\|u\|^2-\|v\|^2}{\|v_N-u\|+\|v_N-v\|}
        \to\langle c,v-u\rangle .
    $$
    Applying this to $z_N'$ and $H(g_N)$ gives the limits $\langle c,z_j-z_i\rangle$ and $\langle c,H(p_j)-H(p_i)\rangle$, respectively.
    So $|\langle c,w_j-w_i\rangle|\le2a+3\Delta$ for every unit vector $c$, which is \eqref{eq:w}.

    Let $2\le j\le m$.
    By Lemma \ref{lem:Q} we have $H(p_j)-H(p_{j-1})=(\lambda+1)e_j$.
    So
    \begin{equation}\label{eq:edge}
        \|z_j-z_{j-1}\|\ge\langle e_j,z_j-z_{j-1}\rangle=\lambda+1+\langle e_j,w_j-w_{j-1}\rangle ,
    \end{equation}
    and by \eqref{eq:twenty}, \eqref{eq:w} and $\lambda\ge20$ this is positive.
    From $d(x_{j-1},x_j)=L(s_j)+\tau=\lambda+\tau$ we obtain
    $$
        \|z_j-z_{j-1}\|+\kappa+\tau\le d(f(x_{j-1}),f(x_j))\le\lambda+\tau+a .
    $$
    By \eqref{eq:edge} this gives $a\ge1+\kappa+\langle e_j,w_j-w_{j-1}\rangle$.
    We add these inequalities.
    With $w_j'=w_j-w_1$ we have
    $$
        \sum_{j=2}^m\langle e_j,w_j-w_{j-1}\rangle=\langle e_m,w_m'\rangle+\sum_{j=2}^{m-1}\langle e_j-e_{j+1},w_j'\rangle\ge-20(1+m\delta)\ge-40 ,
    $$
    because $\|e_j-e_{j+1}\|\le\delta$ and $\|w_j'\|\le20$.
    Dividing by $m-1$ we get the proposition.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:lift}(b)]
    By Lemma \ref{lem:metric} and Proposition \ref{prop:lower} we have
    $$
        \frac a\varepsilon\ge\frac{1+\frac{2n-1}{n-1}(1+\alpha)-\frac{40}{m-1}}{(2n-1)(1+\alpha)+(n-1)\tau}
    $$
    for every $f$ as in the theorem.
    If $\alpha,\tau\to0$ and $m\to\infty$, the right-hand side tends to
    $$
        \frac1{2n-1}\Big(1+\frac{2n-1}{n-1}\Big)=C_n .
    $$
\end{proof}

\section{Remarks and questions}

\begin{remark}
    The accompanying Lean file verifies for $n=2$ that $A_3\le\varepsilon$ and derives the estimate in Remark \ref{rem:rate}, which gives Theorem \ref{thm:main}(c) after division by $3N$ and passage to the limit.
    The case $n\ge3$, the results on quasimorphisms and the statements on lifts are not formalized.
    We tested the quasimorphisms and the inequalities in Lemmas \ref{lem:q}--\ref{lem:words} numerically on random words.
\end{remark}

\begin{remark}
    Let $n=2$ and suppose that \eqref{eq:hom} is assumed only with $d$ in place of $\hd$, that is, $2\ell(pq)\le\ell(p^2q^2)+\varepsilon$ for all $p,q$.
    Let $g,z\in G$ and $g'=zgz^{-1}$.
    With $p=z^{-1}$ and $q=zg'$ we have $pq=g'$ and $p^2q^2=z^{-1}g'z\,g'=gg'$, so $2\ell(g')\le\ell(g)+\ell(g')+\varepsilon$.
    Hence $\hd\le d+\varepsilon$, and \eqref{eq:hom} holds with $3\varepsilon$ in place of $\varepsilon$.
    We do not know the optimal constants under this weaker assumption.
\end{remark}

\begin{question}
    What are the optimal constants in \eqref{eq:two} if $n=2$ and $2d(x,y)\le d(x^2,y^2)+\varepsilon$ is assumed instead of \eqref{eq:hom}?
\end{question}

\begin{question}
    Is $C_n$ still optimal in Theorem \ref{thm:lift} for spaces $B$ of dimension two or three?
    On the line the only nontrivial isometry is $-I$, and its cost is at most $\varepsilon/n$.
\end{question}

\begin{question}
    For fixed $n$, take $B$ and $R$ as in Theorem \ref{thm:lift}(b).
    Is there a countable group $G$ with a metric satisfying \eqref{eq:hom} for some $\varepsilon>0$ and with $F(G)$ dense in $B$ for which every lift of $\{I,R\}$ has cost at least $C_n\varepsilon$?
\end{question}

\end{document}